\documentclass[11pt,a4paper]{article}
\usepackage[margin=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,booktabs,tabularx,microtype,xurl}
\usepackage[authoryear,round]{natbib}
\let\cite\citep
\usepackage{graphicx}
\usepackage{caption}
\usepackage[hidelinks]{hyperref}
\title{Compact covariance kernels for predicting pooled-representation variance at two language-model scales}
\author{Rongzhen Dai\thanks{Correspondence: \nolinkurl{dairongzhen3@gmail.com}.}\\Independent Researcher, Yangzhou, China\\ORCID: 0009-0005-7165-0080}
\date{11 November 2026}
\begin{document}\maketitle
\begin{abstract}
\textbf{Purpose.} We assess how accurately compact positional covariance summaries predict across-document trace variance after pooling language-model representations. Trace variance is the mean squared Euclidean deviation of a pooled vector. \textbf{Methods.} Selected layers of Qwen2.5-1.5B and Qwen2.5-0.5B use the same 210 texts, split into 105 source and 105 test documents. Seven prespecified tasks cover four sliding-window lengths and three nonuniformly weighted means. Source-fitted five-parameter power and exponential kernels are compared with full covariance, a five-value lookup and simpler baselines. Document bootstrap resamples source and test groups independently and refits both kernels. A post-hoc diagnostic examines position averaging and subsequent kernel compression. \textbf{Results.} The compact families obtain observed aggregate root mean squared relative errors of 2.47--5.39\%. Position averaging changes the task-prediction vector by 2.234\%/1.690\% at 1.5B/0.5B; subsequent power-kernel compression changes it by 0.088\%/0.057\%. These are root mean squared changes after task-wise normalization by test variance. Full covariance has the lowest aggregate error. Lookup is more accurate than power on six tasks at each scale; exponential-recency pooling accounts for power's lower aggregate error relative to lookup. Bootstrap error ranges are broad, and the power--exponential comparison depends on interval construction. \textbf{Conclusion.} For the tested layers and weights, the five-parameter power kernel closely preserves the pooling predictions of lag-averaged source covariance. The larger prediction changes occur when absolute-position structure is removed, especially for recency weighting.
\end{abstract}

\section{Question and related work}
Pooling combines representations at multiple token positions. Its across-document variance depends on positional covariance, so a source covariance can predict that variance in a separate document group. We ask how much of this predictive behavior a compact covariance family preserves, and whether its structure helps beyond storing five source-task variances.

Correlation-decay studies already analyze language through embeddings. Wieczy\'nski and D\k{e}bowski study long-range dependence in word time series using cosine correlations of word2vec embeddings~\cite{wieczynski2025}.
Br\"andel et al.\ measure distance-resolved Jacobian sensitivities of next-token logits to earlier input embeddings~\cite{brandel2026}.

Pooling studies use several distinct covariance objects. Seddik studies pooled-sequence signal recovery using a positional correlation matrix through $\alpha(w)=w^\top Rw$ and $\kappa(w)=\|w\|^2$~\cite{seddik2026}. Hara et al.\ quantify second-order collapse of mean pooling using within-text token-feature covariance~\cite{hara2026}. Yamagiwa and Shimodaira relate mean-embedding norms to embedding variance and analyze artifacts of subword averaging~\cite{yamagiwa2025}. Here the covariance is indexed by token positions and centered across documents, and the target is the empirical transfer of pooled trace variance from source to test documents. These different sampling axes and prediction targets determine which results can be compared.

The earlier archived analysis fitted kernels to one Qwen2.5-1.5B layer, evaluated nonoverlapping block means at five lengths, and described a reference storing the five source-task answers~\cite{paper6prior}. The present benchmark compares covariance kernels with an explicit interpolation of that five-value reference on seven prespecified pooling tasks. It includes source-and-test resampling and a second model scale. A post-hoc diagnostic compares full positional covariance, its lag average and the power kernel to measure how the predictions change at each approximation step.

For normalized pooling weights $w_t$, the lookup linearly interpolates the five source block-mean variances in inverse effective length, $1/N_{\mathrm{eff}}=\sum_t w_t^2$; sliding-window tasks use their window length. The post-hoc source diagnostic averages covariance entries with equal token distance. Across the seven tasks at 1.5B/0.5B, this operation changes predictions by 2.234\%/1.690\% RMS, while approximating the lag average by the power kernel changes them by 0.088\%/0.057\% RMS. Each task's prediction change is divided by its observed test variance before squaring and averaging. For these layers and pooling weights, averaging out absolute position changes predictions more than the subsequent power-kernel compression. The task-level comparisons and approximation diagnostic connect the choice of covariance summary to the pooling operations it is intended to support.

\section{Task and covariance representation}
Let $h_{dt}\in\mathbb R^p$ be the representation of document $d$ at position $t$, and $\mu_t=\mathbb E_d h_{dt}$. Define the trace covariance
\[
K_{ts}=\mathbb E_d[(h_{dt}-\mu_t)\cdot(h_{ds}-\mu_s)].
\]
For a declared positional weight vector $w$, the pooled representation is $z_d(w)=\sum_t w_t h_{dt}$. Its trace variance satisfies
\begin{equation}
Q(w)=\mathbb E_d\|z_d(w)-\mathbb E_d z_d(w)\|^2=w^\top K w.
\label{eq:risk}
\end{equation}
This is covariance propagation for a specified linear task. It holds for nonstationary and non-Gaussian representations. The empirical transfer question is whether a source estimate of $K$ or a fitted kernel predicts $Q$ in separate test documents.

For an average over a set of weight vectors $w_b$, define $F=B^{-1}\sum_b w_b w_b^\top$; the target is $\operatorname{tr}(FK)$. For a stationary approximation $k(r)$, its prediction is
\begin{equation}
\widehat Q_F=\sum_{r=0}^{255}a_F(r)k(r),\qquad
 a_F(r)=\sum_{|t-s|=r}F_{ts}.
\label{eq:weights}
\end{equation}
The full source covariance uses $\operatorname{tr}(F\widehat K)$ directly. Sample centering always occurs across documents at fixed positions. A document's own temporal mean is retained in the measurement.

Both compact families have a constant background, a short exponential component with fixed one-token length, a longer component, and diagonal variance:
\begin{align}
k_P(r)&=b+s e^{-|r|}+a(1+|r|/8)^{-\alpha}+\eta\mathbf1_{r=0},\\
k_E(r)&=b+s e^{-|r|}+a e^{-|r|/\ell}+\eta\mathbf1_{r=0}.
\end{align}
The five stored real values are $V,b,s,a$ and $\alpha$ or $\ell$, with $\eta=V-b-s-a$. Coefficients obey $b,s,a\ge0$ and $b+s+a\le V$; $\alpha\in[0.05,4]$, $\ell\in[8,512]$. Each component is a positive-semidefinite covariance on integer positions. The regularized power is a positive mixture of exponentials. For the source mixture covariance $\widehat K$ defined below, the lag statistic and diagonal scale are
\[
\widehat C(r)=\frac{1}{256-r}\sum_{t=0}^{255-r}\widehat K_{t,t+r},
\qquad V=\widehat C(0).
\]
The fit minimizes the unweighted normalized objective
\[
J(\theta)=\sum_{r=1}^{127}\left[\frac{\widehat C(r)-k_\theta(r)}{V}\right]^2
\]
with the stated coefficient and shape constraints. Each shape search uses an 81-point logarithmic grid followed by bounded local refinement; $V$ remains the measured source scale. Task outcomes do not enter this fit. The historical fitting range $r=1,\ldots,127$ is retained; task predictions use the fitted family through $r=255$, including extrapolation beyond the fitting range. Online Resource 1 gives the saved parameters and all lag values.

\section{Documents, models and pooling tasks}
\subsection{Frozen inputs and representation layers}
The texts were selected from the train split of NeelNanda/pile-10k. The document archive contains 70 unique eligible texts per domain in Wikipedia, arXiv and GitHub. Alternation in cached source order assigns 35 source and 35 test documents per domain, after excluding all 96 texts from the preliminary experiment. Full-text hashes identify membership. The 210-document study and the preliminary 96-document study have separate roles. Online Resource 1 supplies the pinned dataset revision, the preliminary exclusion manifest, the exact model revisions and file hashes, and the extraction scripts. The reconstructed source rows, full-text hashes, group membership and input IDs agree with the archived selection. The 1.5B analysis is a retrospective extension of previously inspected representations. The seven primary tasks and the second-scale layer were specified before their respective evaluations; the lag-average and task-influence diagnostics were added after inspecting the benchmark results.

The official Qwen2.5-1.5B base model has 28 layers~\cite{qwen15}. The original representation archive uses hidden-state index 24 and has hidden dimension 1536. Its archived array contains all 210 documents over positions 64--319 of 512 native-token inputs. Reconstructing domain covariance and all five historical test statistics matches the saved original summaries to numerical precision.

The official Qwen2.5-0.5B base model has 24 layers~\cite{qwen05}. Before inference, we fixed hidden-state index $\operatorname{round}[(24/28)\times24]=21$. The resulting representation archive has hidden dimension 896. Tokenizer files have identical SHA256, so the exact saved input IDs are reused. A complete local frozen checkpoint generates all 210 representations with float16 inference. Source fits are saved before evaluating test statistics. The two scales share document identity, tokenizer and source/test split, with approximately matched relative layer depths.

\subsection{Tasks fixed before their evaluation}
The primary aggregate consists of seven tasks. Four average the across-document variance of every noncircular sliding-window mean of length 24, 48, 96 or 192 within the same 256 positions. Every valid start is retained, so each task specifies its own average of quadratic forms. Three use one normalized weight vector over all positions: weights proportional to $t+1$, $\exp[-(255-t)/64]$, and $\sin^2[\pi(t+1/2)/256]$, respectively, for $t=0,\ldots,255$. The first two give later positions greater weight.

A secondary signed contrast subtracts the mean of the last 128 positions from that of the first 128. Its weights sum to zero, removing the constant-background contribution exactly. The seven positive-mean tasks form the declared primary aggregate; the contrast is reported separately.

The source and test populations are balanced domain mixtures. For domain $j$, let $\widehat K_j$ be its unbiased $256\times256$ trace-covariance matrix across $n=35$ documents, and set $K_c=\frac13\sum_{j=1}^3\widehat K_j$. Write $\widehat\mu_{jt}\in\mathbb R^p$ for its mean representation at position $t$ and $\widehat\mu_t=\frac13\sum_j\widehat\mu_{jt}$. The fixed-mixture estimate is
\[
(\widehat K_{mix})_{ts}=\left(1-\frac{2}{3n}\right)(K_c)_{ts}
+\frac13\sum_{j=1}^3
(\widehat\mu_{jt}-\widehat\mu_t)\cdot
(\widehat\mu_{js}-\widehat\mu_s).
\]
The factor $1-2/(3n)$ corrects for the finite-sample variance of the empirical domain means. The same correction is applied to source and test tasks. Research-design, implementation and drafting assistance from AI tools is described in Statements and Declarations.

\subsection{Comparators and uncertainty}
The independent-position reference uses $V\sum_t w_t^2$. For the constant-background reference, set $\beta=\min\{1,\max[0,127^{-1}\sum_{r=1}^{127}\widehat C(r)/V]\}$. This clipped mean source-lag background gives
\[
\widehat Q_0(w)=V\left[(1-\beta)\sum_t w_t^2+\beta\left(\sum_t w_t\right)^2\right].
\]
This baseline preserves diagonal variance $V$; its background parameter is distinct from the compact kernels' fitted $b$. Averaged tasks use the corresponding average of these quadratic forms. The five-value reference stores the full source covariance predictions for nonoverlapping block means at lengths 16, 32, 64, 128 and 256. It predicts another positive-mean task by linear interpolation in $1/N_{eff}$, where $N_{eff}=1/\sum_t w_t^2$; sliding-window tasks use their common window length. This is one explicit lookup rule. Signed contrasts have no lookup prediction under that rule.

The primary error is
\[
\mathrm{rRMSE}=\left[\frac17\sum_{j=1}^7
\left(\widehat Q_j/Q_j-1\right)^2\right]^{1/2}.
\]
All tasks share documents and are correlated. The two model scales also share texts; each model is analyzed separately.

For each model, 500 bootstrap draws independently resample whole source and whole test documents within each domain. Every draw recomputes source covariance summaries, refits both kernels, and recomputes the test task variances using the same document multiplicities across all tasks and methods. The original coefficient constraints, 81-point logarithmic parameter grid and bounded local refinement are retained. Both percentile and basic 95\% intervals are reported for paired rRMSE differences. Resampling quantifies document uncertainty conditional on the selected texts, layers and tasks. Quantile estimates are based on 500 draws.

\section{Results}
\subsection{Prediction on the seven prespecified pooling tasks}
Table~\ref{tab:primary} compares all methods on the complete primary endpoint.

\begin{table}[htbp]\centering\small
\caption{Observed primary rRMSE in percent on the seven prespecified pooling tasks. Full covariance and lookup use source statistics. All methods are evaluated on the same test documents.}\label{tab:primary}
\begin{tabular}{lrrrrrr}\toprule
Scale & Full $K$ & Power & Exponential & Lookup & Constant & Independent\\\midrule
1.5B & 3.70 & 5.12 & 5.39 & 5.31 & 12.52 & 94.92 \\
0.5B & 1.19 & 2.47 & 2.76 & 3.25 & 13.32 & 94.74 \\
\bottomrule\end{tabular}
\end{table}

Both compact families predict the prespecified positive-mean tasks substantially better in aggregate than the independent-position and constant-background references. Full positional covariance gives the lowest aggregate error in both cases. The power family has lower observed aggregate rRMSE than the exponential and lookup references. Table~\ref{tab:uncertainty} reports paired uncertainty.

Figure~\ref{fig:tasks} shows the task-specific errors. Lookup is more accurate than power in six of seven tasks at each scale. Power's lower aggregate point error is driven by the exponential-recency task: absolute relative errors are 7.53\% versus 10.70\% at 1.5B and 4.04\% versus 7.65\% at 0.5B. As a post-hoc influence diagnostic, the other six tasks give power/lookup rRMSE of 4.60\%/3.71\% and 2.10\%/1.60\%, respectively. This influence diagnostic retains the seven-task primary endpoint for the main comparison. Full per-task predictions and errors for all methods are in Online Resource 1. The constant-background reference is also more accurate than power in four tasks at 1.5B and three at 0.5B, despite its larger aggregate error.

\begin{figure}[htbp]\centering
\includegraphics[width=\linewidth]{figures/Fig1.pdf}
\caption{Signed relative prediction error, $100(\widehat Q/Q-1)$, for each primary task at (a) Qwen2.5-1.5B and (b) Qwen2.5-0.5B. SW denotes sliding-window length, Linear denotes linearly increasing weights, and Exp64 denotes exponential-recency weights with length 64. Lag average is the post-hoc 256-value source diagnostic defined in Section~\ref{sec:lagdiagnostic}. Lines connect task categories for readability. Errors closer to zero are more accurate}\label{fig:tasks}
\end{figure}

\subsection{Source-and-test uncertainty}
Table~\ref{tab:uncertainty} reports paired comparisons and absolute-error resampling ranges.

\begin{table}[htbp]\centering\small
\caption{Whole-source-and-test bootstrap with source refitting. (A) Paired rRMSE differences in percentage points; positive values favor power. (B) Central 95\% ranges of absolute rRMSE in percent from the same 500 source-and-test resampling draws.}\label{tab:uncertainty}
(A) Paired differences\par\smallskip
\begin{tabular}{llrrr}\toprule
Scale & Comparison & Difference & Percentile 95\% & Basic 95\%\\\midrule
1.5B & Exponential $-$ power & 0.267 & [-0.015,0.315] & [0.220,0.550] \\
1.5B & Lookup $-$ power & 0.183 & [-0.710,1.304] & [-0.938,1.076] \\
0.5B & Exponential $-$ power & 0.293 & [-0.155,0.324] & [0.263,0.741] \\
0.5B & Lookup $-$ power & 0.776 & [-0.342,1.571] & [-0.018,1.894] \\
\bottomrule\end{tabular}
\par\medskip(B) Absolute-error ranges\par\smallskip
\begin{tabular}{lrrr}\toprule
Scale & Power point & Power central 95\% & Exponential central 95\%\\\midrule
1.5B & 5.12 & [1.30,12.42] & [1.46,12.62] \\
0.5B & 2.47 & [0.77,8.53] & [0.79,8.64] \\
\bottomrule\end{tabular}
\end{table}

All percentile intervals include zero. Both basic intervals for exponential minus power are positive, whereas the two constructions disagree on whether zero is excluded. The lookup comparisons include zero under both constructions. The power--exponential comparison therefore depends on interval construction. The absolute-error resampling ranges are wide relative to the paired point differences. The source bootstrap also changes the fitted decay parameters. No bootstrap fit is flagged at a shape-parameter bound in either model: the recorded flag tests whether $\alpha$ or $\ell$ lies within $10^{-5}$ of either declared endpoint.

\subsection{Post-hoc source-lag-average diagnostic}\label{sec:lagdiagnostic}
To examine where the compact approximation changes predictions, retain all 256 empirical source lag averages $\widehat C(r)$ from Section 2 and use $\widehat Q_F^{lag}=\sum_r a_F(r)\widehat C(r)$. This averages positions with equal separation before making task predictions. Its 256 values are computed from source covariance alone.

Table~\ref{tab:lagdiagnostic} compares full positional covariance, this lag average and the power kernel. Relative to lag-average predictions, the five-parameter kernel changes the normalized seven-task prediction vector by only 0.088\%/0.057\% RMS. Discarding absolute position changes that vector by 2.234\%/1.690\% RMS. Both changes use each task's observed test variance as denominator. They are descriptive prediction differences and are not additive components of a causal error decomposition.

\begin{table}[htbp]\centering\small
\caption{Post-hoc lag-average diagnostic. Aggregate rRMSE is in percent. Prediction changes are RMS differences between the indicated predictions, divided task by task by observed test variance. All seven primary tasks are retained.}\label{tab:lagdiagnostic}
\begin{tabular}{lrrrrr}\toprule
& \multicolumn{3}{c}{\shortstack{Test prediction error\\rRMSE (\%)}} & \multicolumn{2}{c}{\shortstack{Change between predictions\\Normalized RMS (\%)}}\\
\cmidrule(lr){2-4}\cmidrule(lr){5-6}
Scale & Full $K$ & Lag average & Power & Full $K$ to lag & Lag to power\\\midrule
1.5B & 3.704 & 5.046 & 5.122 & 2.234 & 0.088 \\
0.5B & 1.192 & 2.442 & 2.469 & 1.690 & 0.057 \\
\bottomrule\end{tabular}
\end{table}

For exponential-recency pooling, full covariance, lag averaging and power give signed errors of 2.28\%/7.44\%/7.53\% at 1.5B and 0.25\%/4.02\%/4.04\% at 0.5B (Figure~\ref{fig:tasks}). In these layers and tasks, the compact power family closely preserves the lag-average predictions, while that position averaging changes predictions appreciably for recency weights. The diagnostic separates position averaging into a 256-value lag summary from its compression into a five-value kernel. Figure~\ref{fig:lag} displays the source lag curve and both kernel extrapolations.

\begin{figure}[htbp]\centering
\includegraphics[width=\linewidth]{figures/Fig2.pdf}
\caption{Source lag covariance and the two saved fitted kernels at (a) Qwen2.5-1.5B and (b) Qwen2.5-0.5B, divided by source diagonal variance $V$. The vertical dashed line marks the last fitted lag, $r=127$; curves continue to the maximum task lag, $r=255$. Lag zero is omitted for visibility}\label{fig:lag}
\end{figure}

\subsection{A background-cancelling contrast}
Table~\ref{tab:contrast} reports the prespecified secondary task separately.

\begin{table}[htbp]\centering\small
\caption{Signed relative prediction error in percent for the first-half minus last-half contrast, reported separately from the primary aggregate.}\label{tab:contrast}
\begin{tabular}{lrrrr}\toprule
Scale & Full $K$ & Power & Exponential & Constant\\\midrule
1.5B & -8.22 & -10.25 & -18.13 & -90.56 \\
0.5B & -4.81 & -7.96 & -15.81 & -90.00 \\
\bottomrule\end{tabular}
\end{table}

Equation~\eqref{eq:weights} removes the constant covariance term when the weights sum to zero. The contrast therefore tests a part of covariance behavior that the background can obscure in positive averages. The displayed values are point comparisons for this one secondary task; the primary bootstrap intervals above concern the declared seven-task aggregate.

\section{Interpretation}
The diagnostic comparison identifies two approximation steps. In the tested layers and pooling tasks, replacing full positional covariance with its lag average changes predictions substantially more than compressing that lag curve with the power kernel. Recency-weighted pooling is particularly sensitive to the absolute-position structure removed by the first step. This connects the choice of covariance summary to the weights used in a pooling calculation.

With five stored values in each representation, the kernels summarize covariance across lags, whereas lookup summarizes five source block-mean variances. Their relative prediction accuracy depends on the pooling weights. Full covariance gives the lowest observed aggregate error. The task-level results and approximation diagnostic provide complementary information for selecting and evaluating a covariance summary. The archived inputs, explicit task weights and competing predictions allow readers to evaluate other covariance approximations under the same design.

\section{Conclusion}
Across the two selected Qwen2.5 layers, the compact covariance families yielded observed aggregate root mean squared relative errors of 2.47--5.39\% on seven prespecified pooling tasks. The post-hoc diagnostic showed that the power kernel closely preserved the lag-average predictions: normalized root mean squared changes were 0.088\% and 0.057\% at 1.5B and 0.5B, compared with 2.234\% and 1.690\% when absolute position was averaged out. The comparison with full covariance and the five-value lookup shows why accuracy should be assessed for the intended pooling weights. For these layers, retaining absolute-position information is especially relevant to recency-weighted pooling.

\section*{Statements and Declarations}
No funding was received, and no competing interests are reported. Code, derived outputs, input-token IDs, document-membership hashes, the frozen task and model-extension plans, and separate representation archives accompany this analysis. The reproducibility README distinguishes checks of recorded statistics, reconstruction using representation arrays, and optional model re-extraction from exact input IDs or the pinned corpus with the archived exclusion list. The 1.5B representations are recovered from the original local archive; the new 0.5B representations and model identity are retained with this analysis. Public model weights are available from the official model repositories. The study uses recorded text inputs and computational model outputs.

\paragraph{Author contributions.} Rongzhen Dai: study direction, research decisions, interpretation, and manuscript review and revision, with the AI assistance specified below.

OpenAI ChatGPT/Codex assisted literature research, analysis design, code, numerical checks and drafting. PaperQA using DeepSeek assisted reference checking. The reported results were generated by the recorded programs from the specified inputs. The author is responsible for reviewing the methods, results and interpretation and for the submitted manuscript.

\paragraph{Online Resource 1.} Code, frozen plans, input-token IDs, document-membership hashes and derived outputs for reproducing the analysis (\texttt{ESM\_1.zip}).
\paragraph{Online Resource 2.} Recovered Qwen2.5-1.5B representations used in the analysis (\texttt{ESM\_2.zip}).
\paragraph{Online Resource 3.} Qwen2.5-0.5B representations used in the controlled extension (\texttt{ESM\_3.zip}).

\clearpage\noindent Public preprint and associated materials: \url{https://doi.org/10.5281/zenodo.25445054}.
\small
\begin{thebibliography}{9}
\bibitem[Br\"andel et~al.(2026)]{brandel2026} M. Br\"andel, S. K\"ohler and O. Rheinbach, How token influence decays with causal distance: evidence across autoregressive language models from 14M to 32B parameters, \emph{Machine Learning: Science and Technology} \textbf{7}, 065009 (2026). \url{https://doi.org/10.1088/2632-2153/aebb8c}.

\bibitem[Dai(2026)]{paper6prior} R. Dai, Correlation scale responses from language model representations to physical observables, author archive (2026). \url{https://doi.org/10.5281/zenodo.23211805}.
\bibitem[Hara et~al.(2026)]{hara2026} T. Hara, H. Kurita, M. Imaizumi, K. Inui and S. Yokoi, Why Mean Pooling Works: Quantifying Second-Order Collapse in Text Embeddings, in \emph{Proceedings of ACL 2026, Volume 1: Long Papers}, pp. 47180--47201 (2026). \url{https://doi.org/10.18653/v1/2026.acl-long.2183}.
\bibitem[Qwen Team(n.d.-a)]{qwen05} Qwen Team (n.d.-a), Qwen2.5-0.5B, official model card and weights. \url{https://huggingface.co/Qwen/Qwen2.5-0.5B}.
\bibitem[Qwen Team(n.d.-b)]{qwen15} Qwen Team (n.d.-b), Qwen2.5-1.5B, official model card and weights. \url{https://huggingface.co/Qwen/Qwen2.5-1.5B}.
\bibitem[Seddik(2026)]{seddik2026} M. E. A. Seddik, How Does Attention Help? Insights from Random Matrices on Signal Recovery from Sequence Models, arXiv:2605.06826v1 (2026). \url{https://arxiv.org/abs/2605.06826v1}.
\bibitem[Wieczy\'nski and D\k{e}bowski(2025)]{wieczynski2025} P. Wieczy\'nski and {\L}. D\k{e}bowski, Long-Range Dependence in Word Time Series: The Cosine Correlation of Embeddings, \emph{Entropy} \textbf{27}, 613 (2025). \url{https://doi.org/10.3390/e27060613}.
\bibitem[Yamagiwa and Shimodaira(2025)]{yamagiwa2025} H. Yamagiwa and H. Shimodaira, Norm of Mean Contextualized Embeddings Determines their Variance, in \emph{Proceedings of COLING 2025}, pp. 7778--7808 (2025). \url{https://aclanthology.org/2025.coling-main.521/}.
\end{thebibliography}
\end{document}